\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage[nottoc,notlot,notlof]{tocbibind}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
 urlcolor=blue!45!black,pdftitle={Parity information in a rough cofactor and exact reconstruction thresholds},
 pdfauthor={Brice Pouly},pdfsubject={Signed observation cells and arithmetic reconstruction}}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}{Lemma}[section]
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\PX}{\mathbb P_X}
\newcommand{\EX}{\mathbb E_X}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\one}{\mathbf 1}
\newcommand{\ly}{\lambda_y}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}

\setlist{nosep}
\allowdisplaybreaks[2]

\title{Parity information in a rough cofactor\\and exact reconstruction thresholds}
\author{Brice Pouly\thanks{Research and writing with AI assistance.}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Remove the prime powers of base at most $y$ from an integer $n$ sampled uniformly on $(X,2X]$. Given the remaining cofactor and $n\bmod M$, we study the joint Liouville sign of the small parts of $n,n+1,3n+1,3n+2$. For $y=X^{1/(C\log\log X)}$, $C>0$ fixed, we determine the first-order law of the signed observation cells uniformly for $1\le M\le y$. Guessing the integer, certifying it, predicting the sign and certifying it have a common Dickman transition, with error $O_C(1/\log y)$ for all $M$, and distinct first corrections. The signed law also holds under von Mangoldt weighting of the cofactor. For prime cofactors counted with unit weight, the variation of prime density contributes a further term, visible when $\log M$ is of order $\sqrt{\log X}$. For products of unlabelled cofactors we deduce almost-everywhere reconstruction from a polynomial-ratio estimate of Wang and Xu and sharpen the local collision count by Pell equations. For three neighbouring small parts we determine the subpolynomial cutoff for predicting $\lambda(n)$ and construct a positive-density set on which the three observations recover the integer while each pair has many compatible origins.
\end{abstract}

\section{What the quotient reveals}
Factor a positive integer $m$ as $S_y(m)R_y(m)$, where
\[
 S_y(m)=\prod_{p\le y}p^{v_p(m)},\qquad R_y(m)=m/S_y(m).
\]
We call these the small part and the rough cofactor. Both are one at
$m=1$. Write $\lambda(m)=(-1)^{\Omega(m)}$, counting prime factors with
multiplicity. For the ordered arguments $n,n+1,3n+1,3n+2$, write $S_i,R_i$
for their two factors, starting at $i=0$. Our principal target is
\[
 Z(n)=\lambda(S_0S_1S_2S_3).
\]
The full quartic sign contains the further factor
$\lambda(R_0R_1R_2R_3)$.

Consider $30<n\le60$ and $y=5$. On learning $R_0=11$, the observer can
list the three candidates: the interval $30/11<s\le60/11$ contains
$s=3,4,5$, all of them smooth. Their small parts are
\[
\begin{array}{c|c|c}
 n&(S_0,S_1,S_2,S_3)&Z(n)\\ \hline
 33&(3,2,100,1)&+1\\
 44&(4,45,1,2)&+1\\
 55&(5,8,2,1)&-1
\end{array}
\]
Returning $+1$ succeeds twice in three trials; returning a specified
integer succeeds once in three. Giving the residue modulo three
distinguishes all three rows. Other observations leave several possible
integers with a common sign. The asymptotic cell laws below retain these
differences, which the leading Dickman transition alone does not resolve.

\subsection{The experiment and its transition}
Let $X$ be an integer tending to infinity, and put
\[
 L=\log X,\qquad y=X^{1/(C\log L)},\qquad C>0\text{ fixed}.
\]
Logarithms are natural, except in entropies, which are measured in bits.
Write $\PX,\EX$ for the uniform law on the $X$ integers in $(X,2X]$.
The observation is $O_M=(R_0,n\bmod M)$, where $M\ge1$ is an integer.
Its cell consists of all rows returning that value. Define
\[
 m_M=\EX(Z\mid O_M),\qquad
 D_X(M)=\sup_{|W|\le1}|\EX[ZW(O_M)]|=\EX|m_M|.
\]
Tests may depend on $X$ and on the entire observed cell. The optimal
probability of a correct sign decision is $(1+D_X(M))/2$.
Let $B_X(M)$ be the best probability of guessing the integer, and let
$Q_X(M)$ be the probability of a singleton cell. An error-free decoder
allowed to abstain certifies the integer precisely on those cells.
The analogous probability for certifying $Z$ is $\PX(|m_M|=1)$.
Reconstruction means uniqueness in the dyad, with unrestricted decoding cost.

Let $\rho$ be the Dickman function, equal to one on $[0,1]$ and satisfying
$u\rho'(u)=-\rho(u-1)$ for $u>1$. Write
\[
 F(a)=e^{-\gamma}\int_0^a\rho(u)\dd u,\qquad F(\infty)=1,
 \qquad V(y)=\prod_{p\le y}(1-1/p),
\]
where $\gamma$ is Euler's constant. We use $P^+(1)=1$.

\begin{theorem}[Prediction and reconstruction]\label{thm:transition}
Uniformly in all integers $M\ge1$, each of
\[
 D_X(M),\quad B_X(M),\quad Q_X(M),\quad
 \PX(|m_M|=1),\quad I(Z;O_M)
\]
equals each of the following quantities with additive error
$O_C(1/\log y)$:
\begin{equation}\label{eq:transition}
 \PX(S_0\le M),\qquad
 V(y)\sum_{\substack{s\le M\\P^+(s)\le y}}\frac1s,\qquad
 F\left(\frac{\log M}{\log y}\right).
\end{equation}
If $\log M/\log y\to a\in[0,\infty]$, then $|m_M|$ converges in law to
$(1-F(a))\delta_0+F(a)\delta_1$.
\end{theorem}

The reconstruction part has a direct geometric explanation. If
$r=R_0>X/M$ and $(r,M)=1$, the missing multiplier $s$ lies in an interval
of length less than $M$, and its residue modulo $M$ is known. This
identifies the row. To control the other cells, one must prove
cancellation between their signs while allowing the candidate
multipliers to vary. Section~\ref{sec:transition} supplies the aggregate
estimate that makes this passage possible.

At $M\asymp y$ the limiting information is $e^{-\gamma}$ bit. At $M=1$
all five quantities tend to zero, but their first-order terms differ.

\begin{corollary}[The cofactor alone]\label{cor:constants}
For $M=1$, the following limits hold under both the uniform law and
the law proportional to $\Lambda(R_0)$. The middle column omits $e^{-\gamma}$.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lll@{}}
\toprule
Quantity&Coefficient&Limit after scaling by $\log y$\\
\midrule
Integer certified, $Q_X(1)$&$4/3$&$0.748612644756\ldots$\\
Sign certified, $\PX(|m_1|=1)$&$3\sqrt2\log(1+\sqrt2)-2$&$0.976575361716\ldots$\\
Integer guessed, $B_X(1)$&$2$&$1.122918967134\ldots$\\
Sign correlation, $D_X(1)$&$\dfrac{\sqrt\pi\,\Gamma(1/4)}{2\Gamma(3/4)}$&$1.472179080316\ldots$\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}

For sign prediction, the gain in success probability over $1/2$ is half
the correlation in the last row. Theorem~\ref{thm:cells} gives the
underlying signed cell law up to $M=y$. The proof groups a residue class
by its least candidate multiplier $s$, so its successive members are
$s,s+M,\ldots$. It can then sum the arithmetic error over $s$, even
when a particular list occurs only on a short interval of cofactors.

\subsection{Relation to previous work}
The distribution of the small part belongs to the classical Kubilius
model. Tenenbaum~\cite[Theorem~1, (1.7), and Corollary~2]{Tenenbaum1999}
gives a total-variation approximation under uniform sampling;
subtracting the estimates up to $2X$ and $X$ gives the dyadic version.
Pinsky~\cite[Theorem~1]{Pinsky2019} identifies the Dickman limit for the
harmonic law on smooth integers, and Jaramillo and
Yang~\cite[Lemma~5.2]{JaramilloYang} give a quantitative estimate for
the associated sum of geometric prime exponents. These results describe
the missing factor. Our question is how that distribution enters a
decision about a prescribed sign after the quotient and a residue have
been observed.

The truncated Liouville function $\ly(n)=\lambda(S_y(n))$ also has an
established literature. Cassaigne, Ferenczi, Mauduit, Rivat and
S\'ark\"ozy~\cite[Theorems~4--5 and Lemma~4]{CFMRS1999} study its
progression sums and correlations, and pass from correlations to
frequencies of binary words. Daboussi and
S\'ark\"ozy~\cite[Corollaries~1--2]{DaboussiSarkozy2003} obtain a
local-product formula and binary cancellation when $y\to\infty$ and
$y=X^{o(1)}$. Our dispersion estimate retains roughness, mobile
multipliers and residue restrictions, with an error that remains small
after summing over cells. The error $\exp(-u/8)$ in the latter reference,
where $u=\log X/\log y$, does not by itself provide the first-order
precision needed here for every fixed $C>0$.

\emph{Reconstruction and sign prediction from sampled prime factors}
\cite{PoulyReconstruction} uses harmonic sampling and distinguishes
guessing, certification and sign prediction. Its Theorems~23.1 and~25.1
concern a rough cofactor and a message about three neighbouring small
parts, with a communication law involving four Dickman variables.
Its Lemma~24.2 supplies a methodological antecedent: an exact-valuation
transfer with mobile slopes and summed remainders. Here the extra data
are the actual residue of the origin, the target is $\lambda(S_0S_1S_2S_3)$,
and the row is uniform on a dyad. The signed cells retain first-order
information even when the leading Dickman limit is zero.

Two related observations give different candidate sets.
\emph{Shifted-cofactor cancellation and a multiplicity threshold for product representations} \cite{PoulyShifted} samples two factors independently with harmonic weights and reveals their product. In \emph{Observations and Shift Decoding in Divisor Incidences} \cite{PoulyIncidences}, a list of guesses concerns a hidden displacement in a divisor incidence. Here a candidate is an integer in one dyad with a prescribed rough cofactor and residue.

The signed cell law gives four distinct decision corrections at growing
modulus, with an explicit extra term for prime cofactors counted with
unit weight. Section~\ref{subsec:wider} separates the contribution of
the classical smooth-number marginal from the contribution of the
signs within a cell.
The reconstruction conclusion for unlabelled products in
Section~\ref{sec:products} is an application of Wang and
Xu~\cite[Lemma~2.7]{WangXu2024}; the Pell argument there gives a sharper
count with the removed factor left as a parameter.

Sections~\ref{sec:transition} and~\ref{sec:cells} prove the transition
and first-order laws. Sections~\ref{sec:signs} and~\ref{sec:residues}
vary the sign and the residues. Sections~\ref{sec:products}
and~\ref{sec:neighbours} change the observations, and the last section
relates these experiments to the full quartic sign under their
respective sampling laws.
\section{The distribution inside and outside the reconstruction range}
\label{sec:transition}
\subsection{The size of the missing factor}
Write $\pi_y(s)=V(y)\one_{P^+(s)\le y}/s$. Under this probability law
the prime exponents are independent and
$\Prob(v_p(s)\ge a)=p^{-a}$ for $p\le y$. For fixed $v,c>0$,
\begin{equation}\label{eq:moment}
 \frac1X\sum_{t\le cX}S_y(t)^{v/\log y}\ll_{v,c}1,
 \qquad \E_{\pi_y}s^{v/\log y}\ll_v1.
\end{equation}
Indeed, the first weight has nonnegative divisor increments. Counting
multiples bounds its mean by $c$ times the Euler product for the second
expectation. Its factor at $p$ is
\[
 \frac{1-1/p}{1-p^{-1+v/\log y}}
 =1+O_v\left(\frac{\log p}{p\log y}\right).
\]
Here $p^{v/\log y}-1\ll_v\log p/\log y$, and Mertens' estimate for
$\sum_{p\le y}\log p/p$ proves~\eqref{eq:moment}. Markov's inequality
at this exponent gives a factor $L^{-C\eps v}$ on $s>X^\eps$.
Thus, for fixed $C,\eps>0$, the tail is $O_{A,C,\eps}(L^{-A})$ at
every prescribed order $A$, by choosing $v$ afterwards.

The following marginal comparison is a special case of
Tenenbaum's Kubilius estimate~\cite[Theorem~1 and Corollary~2]{Tenenbaum1999}.
We retain a short sieve proof because its normalization is also used
below. For smooth $s\le X^{1/10}$, rows with $S_0=s$ correspond to
rough integers in $(X/s,2X/s]$. Apply the one-dimensional fundamental
lemma at level $(X/s)^{1/2}$~\cite[Theorem~3.6]{Ford}. The local density
is $1/p$, and each counting remainder is at most two. The ratio of the
logarithmic level to $\log y$ is $\gg C\log L$; the fundamental-lemma
error $\exp(-u\log u+O(u\log\log u))$ is therefore $O_{A,C}(L^{-A})$
for every fixed $A$. The rounding errors sum to $O(X^{11/20})$.
Together with~\eqref{eq:moment} and $\sum_s\pi_y(s)=1$, this proves
\begin{equation}\label{eq:kubilius}
 \sum_s|\PX(S_0=s)-\pi_y(s)|\ll_{A,C}L^{-A}.
\end{equation}
In particular,
\begin{equation}\label{eq:bandmass}
 \PX(M<S_0\le2M)\ll_C\frac1{\log y}
\end{equation}
uniformly in $M$, by summing $1/s$ over an interval of fixed
multiplicative ratio.

For $M\le y$, the model mass up to $M$ is exactly $V(y)H_M$, where
$H_M=\sum_{j=1}^M1/j$. Since $F(a)=e^{-\gamma}a$ on $[0,1]$ and
$V(y)=(e^{-\gamma}/\log y)(1+O(1/\log y))$, its difference from
$F(\log M/\log y)$ is $O(1/\log y)$. For $M>y$, put $b=\lfloor y\rfloor$
and $a_b=\sum_{p\le b}\log p/p=\log y+O(1)$. In the notation of
Jaramillo and Yang~\cite[Lemma~5.2]{JaramilloYang},
$\log s/a_b$ is their $S_b$, and the distribution error at argument
$u>0$ is $O((1+u^{-2})/\log b)$. Here $u=\log M/a_b\ge1/2$
eventually. Replacing $a_b$ by $\log y$ costs $O(1/\log y)$ even for
unbounded $M$: the identity
$u\rho(u)=\int_{u-1}^{u}\rho(v)\dd v$ for $u\ge1$ shows that
$u\rho(u)$ is bounded, so $t\mapsto F(e^t)$ is Lipschitz.
This proves the comparison of the final two expressions in
\eqref{eq:transition}.

\subsection{An aggregate transfer for moving multipliers}
The multiplier list changes with the observation. A comparison valid
only for fixed affine forms would not control the total error. We first
record the summed estimate, including its norm and the order in which
its parameters are chosen.

\begin{lemma}[Aggregate comparison with the local model]
\label{lem:transfer}
Let $1\le M\le U\le X^{1/10}$ and $W_0=X/U$. Let $\mathcal P$ be any
subfamily of pairs
\[
 (s,t)\in(U,2U]^2\cap\N^2,\qquad s\equiv t\pmod M,
 \qquad s,t\le X^{1/10}.
\]
For every pair choose an interval
$I_{s,t}\subseteq(X/s,2X/s]\cap(X/t,2X/t]$, and put
\[
 \mathbf b_{s,t}(r)=(r,sr+1,3sr+1,3sr+2,tr+1,3tr+1,3tr+2).
\]
For arbitrary functions $F_{s,t}:\N^7\to[-1,1]$, let
$f_{s,t}(r)=F_{s,t}(S_y(\mathbf b_{s,t}(r)))$, with $S_y$ applied
coordinatewise. Let $\mu_{s,t}$ be the same expectation under
independent Haar variables $r_p\in\Z_p$ at $p\le y$. For every fixed
$A>0$,
\begin{equation}\label{eq:aggregate}
 \sum_{(s,t)\in\mathcal P}
 \left|\sum_{r\in I_{s,t}\cap\Z}f_{s,t}(r)
       -|I_{s,t}|\mu_{s,t}\right|
 \ll_{A,C}\frac{W_0U^2}{M}L^{-A}.
\end{equation}
The estimate is uniform over the tests and intervals, with no lower
bound on interval length. In particular, each interval may be further
restricted.

The same bound holds when the sum is over prime $r$, $|I_{s,t}|$ is
replaced by $\int_{I_{s,t}}\dd u/\log u$, and the local variables have
normalized Haar law on $\Z_p^\times$.
\end{lemma}

\begin{proof}
Multivariate divisor inversion gives
\[
 F(\mathbf a)=\sum_{d_i\mid a_i}\Delta F(\mathbf d),\qquad
 \Delta F(\mathbf d)=\sum_{e_i\mid d_i}F(\mathbf e)
                         \prod_{i=0}^6\mu(d_i/e_i),
\]
and hence $|\Delta F(\mathbf d)|\le\prod_{i=0}^6 2^{\omega(d_i)}$.
This majorant is independent of the test. Retain tuples with
$\prod_i d_i\le X^{1/10}$. A compatible tuple prescribes one residue
class modulo the least common multiple of the reduced linear
congruence moduli. Counting it in an interval costs at most two in
rounding. Summing a fixed divisor function over products bounds the
absolute coefficients by $O(X^{1/10}L^c)$, with $c$ absolute. Since
$\#\mathcal P\ll U^2/M$ and $W_0\ge X^{9/10}$, the total rounding
error is negligible compared with the right side of~\eqref{eq:aggregate}.

A discarded tuple has some $d_j>X^{1/70}$. For a fixed $v>0$, its
absolute contribution is bounded by the sum over $0\le j\le6$ of
\begin{equation}\label{eq:tailmajorant}
 L^{-Cv/70}S_y(b_j)^{v/\log y}
                  \prod_{i=0}^6\tau(S_y(b_i))^2.
\end{equation}
We used $\sum_{d\mid a}2^{\omega(d)}\le\tau(a)^2$ and the Rankin
factor $X^{-v/(70\log y)}=L^{-Cv/70}$.

To average this expression with mobile $s,t$, observe that for every
nonnegative function $G$,
\begin{equation}\label{eq:marginal}
 \frac{M}{W_0U^2}\sum_{(s,t)\in\mathcal P}\sum_{r\in I_{s,t}}G(rs)
 \ll\frac1X\sum_{n\le2X}\tau(n)G(n).
\end{equation}
For each $(r,s)$ there are $O(U/M)$ partners $t$, and $n=rs$ has at
most $\tau(n)$ representations. The same estimate holds for $rt$.
An argument depending only on $r$ instead gives the marginal
$W_0^{-1}\sum_{W_0/2<r\le2W_0}G(r)$.

Apply H\"older with fixed exponents to the seven factors in
\eqref{eq:tailmajorant}; then separate the representation weight
$\tau(n)$, the divisor moments and the small-part moment. Each of the forms $n+1$, $3n+1$ and $3n+2$ is injective in $n$, with values at most $7X$.
Thus~\eqref{eq:moment} and
$x^{-1}\sum_{b\le x}\tau(b)^j\ll_j(\log(2x))^{O_j(1)}$ give
\[
 \frac{M}{W_0U^2}\sum_{(s,t)\in\mathcal P}\sum_{r\in I_{s,t}}
 S_y(b_j)^{v/\log y}\prod_i\tau(S_y(b_i))^2\ll_v L^{c_0},
\]
where $c_0$ is independent of $v$. For the $r$ marginal, the divisor
increment argument for~\eqref{eq:moment} applies with interval scale
$W_0$ and the same cutoff $y$; here $y<W_0$ for large $X$.

In the Haar model each linear form has content at most two, so
$\Prob(p^a\mid hr_p+b)\le2p^{-a}$. Fixed divisor moments have factors
$1+O_j(1/p)$, while the small-part exponent contributes an additional
bounded factor depending on $v$, as in~\eqref{eq:moment}. H\"older
therefore gives the same bound on the model side, after multiplication
by $|I_{s,t}|$ and summation. Choose the H\"older exponents first and
then $v$ so that $Cv/70>A+c_0$. Both tails are then bounded by the
right side of~\eqref{eq:aggregate}.

For prime $r$, the first small part is one and can be omitted. A
retained tuple gives $O(1)$ classes modulo $q\le X^{1/10}$; its total
absolute coefficient at fixed $q$ is $\ll\tau(q)^{c_1}$. Non-unit
classes contain no prime in the interval, since $r>q$. The classical
Bombieri--Vinogradov theorem with maxima over reduced classes and
prefix endpoints~\cite[Theorem~1.1]{Sedunova}, followed by partial
summation, gives an error $O_B(W_0L^{-B})$ for every fixed $B$.
The available level is ample: $X^{1/10}\ll W_0^{1/2}L^{-B}$.
Divisor weights are absorbed by Cauchy--Schwarz, the trivial bound
$O(W_0/\varphi(q))$, and
$\sum_{q\le X^{1/10}}\tau(q)^j/\varphi(q)\ll_j L^{O_j(1)}$.
This is the usual classical theorem; see also~\cite[Chapter~17]{IwaniecKowalski}.
On the actual side the tails are bounded by allowing all integer $r$;
on local units use $\Prob(p^a\mid hr_p+b)\le2/\varphi(p^a)$.
Increasing $B$ and choosing $v$ last proves the prime assertion.
\end{proof}

\subsection{Two rows with the same rough part}
For $n=rs$, with $r$ rough and $s$ smooth, write
\[
 Z_s(r)=\lambda(s)\ly(sr+1)\ly(3sr+1)\ly(3sr+2).
\]
The next bound supplies cancellation in cells too large to enumerate.

\begin{lemma}[Dispersion on one band]\label{lem:dispersion}
Suppose $M\le U\le X^{1/10}$. Restrict the sum in the definition of
$D_X(M)$ to $U<s\le2U$, $s\le X^{1/10}$. Its normalized contribution
is
\[
 \ll_C L^{-7+o(1)}+\frac{\sqrt{M/U}}{\log y}.
\]
If $r$ is restricted to primes, the bound with the same $1/X$
normalization is
$\ll_C L^{-1}(L^{-6+o(1)}+\sqrt{M/U})$.
Both bounds allow a further interval restriction on $r$.
\end{lemma}

\begin{proof}
Put $W_0=X/U$. Group $s$ by its residue modulo $M$ for each $r$.
This refines the observation even when $(r,M)>1$, so the triangle
inequality bounds the desired sign norm by the sum of the absolute
group sums. The upper sieve bounds the number $N$ of possible groups
by $O(MW_0/\log y)$. Cauchy--Schwarz reduces the second factor to
signed pairs with $s\equiv t\pmod M$. There are $O(U^2/M)$ pairs,
each with a common interval in $(W_0/2,2W_0]$.

The six neighbouring forms are
\begin{equation}\label{eq:sixforms}
 hr+1,\quad 3hr+1,\quad 3hr+2,\qquad h=s,t,
\end{equation}
and $r$ must be rough. Two rational roots coincide only when $t/s$
belongs to a fixed finite set. These $O(U)$ pairs each cost
$O(W_0/\log y)$.

For every other pair, a prime $p>L^3$ is good unless it divides a
slope or a nonzero determinant. At a good prime the seven roots,
including zero, are distinct. The zero root is forbidden. At any
other root the probability of an odd valuation is
$(1-1/p)\sum_{j\ge0}p^{-(2j+1)}=1/(p+1)$, so the local signed
mean is exactly
\[
 1-\frac1p-\frac{12}{p+1}.
\]
The exceptional primes above $L^3$ divide an integer of size $X^{O(1)}$
and have reciprocal sum $O(L^{-2})$. All remaining local factors have
modulus at most one. Mertens' theorem gives a product
$L^{-13+o(1)}$. Lemma~\ref{lem:transfer}, with
$F(\mathbf a)=\one_{a_0=1}\prod_{i=1}^6\lambda(a_i)$, transfers
this estimate after summation over all pairs. Consequently the two
Cauchy factors satisfy
\[
 N\ll\frac{MW_0}{\log y},\qquad
 S_2\ll\frac{W_0U^2}{M}L^{-13+o(1)}+\frac{UW_0}{\log y}.
\]
Since $X=W_0U$, their product gives
\[
 \frac{\sqrt{NS_2}}X
 \ll L^{-7+o(1)}+\frac{\sqrt{M/U}}{\log y}.
\]

For prime $r$, $N\ll MW_0/L$. On local units the odd-valuation
probability at a nonzero root is $p/(p^2-1)$, and the product of
$1-12p/(p^2-1)$ is $L^{-12+o(1)}$. The prime transfer and the
exceptional-pair bound $O(W_0/L)$ yield
\[
 S_2\ll\frac{W_0U^2}{ML}L^{-12+o(1)}+\frac{UW_0}{L}.
\]
The asserted prime bound follows from the same Cauchy calculation.
\end{proof}

\subsection{The observable reconstruction event}
\begin{proof}[Proof of Theorem~\ref{thm:transition}]
For $M<X$, take
$\mathcal A=\{R_0>X/M,\ (R_0,M)=1\}$. It is observable, and each
cell on $\mathcal A$ is a singleton. Failure of coprimality costs
$O(L/y+L/X)$, by summing $1/p+1/X$ over $p\mid M$ above $y$.
Moreover $S_0\le M$ implies $R_0>X/M$, whereas $\mathcal A$ implies
$S_0<2M$. Thus~\eqref{eq:bandmass} gives
$\PX(\mathcal A)=\PX(S_0\le M)+O_C(1/\log y)$.
For $M\ge X$, take $\mathcal A$ to be the whole dyad, since the
residue is injective;~\eqref{eq:moment} gives the same formula.

Rows with $s\le M$ cost at most their total mass in the sign norm.
For $s>M$, sum Lemma~\ref{lem:dispersion} over $U=2^jM$ up to
$X^{1/10}$. The generic terms cost $O(L)L^{-7+o(1)}$, and the
square-root terms form a convergent geometric sum. Larger $s$ are
covered by~\eqref{eq:moment}. Since $|m_M|=1$ on $\mathcal A$,
\begin{equation}\label{eq:outside}
 \EX[\one_{\mathcal A^c}|m_M|]
 =D_X(M)-\PX(\mathcal A)\ll_C\frac1{\log y}.
\end{equation}
This proves the correlation and sign-certification assertions and the
claimed limit law. More generally, every measurable $\Phi$ with
$|\Phi(x)|\le x$ on $[0,1]$ satisfies
\[
 \EX\Phi(|m_M|)=\Phi(1)\PX(\mathcal A)+O_C(1/\log y).
\]
For mutual information use
$\Phi(x)=1-h_2((1+x)/2)$, where $h_2$ is binary entropy.
Concavity gives $0\le\Phi(x)\le x$, and
\[
 I(Z;O_M)=\EX\Phi(|m_M|)+H(Z)-1.
\]
Here $1-H(Z)=O((\log y)^{-2})$, because
$|\EX Z|\le D_X(1)\ll1/\log y$.

Conditionally on a cell the integer is uniform, so $B_X(M)$ is the
number of occupied cells divided by $X$. Hence
$\PX(\mathcal A)\le Q_X(M)\le B_X(M)$. If $M\le X^{1/10}$,
the number of cells with $r\le X/M$ is at most
\[
 M\#\{r\le X/M:S_y(r)=1\}\ll X/\log y.
\]
The remaining noncoprime cells cost at most the mass already bounded.
If $X^{1/10}<M<X$, the moment estimate gives
$\PX(\mathcal A^c)=O_{A,C}(L^{-A})+O(L/y+L/X)$ for every fixed
$A$. This proves both integer-reconstruction assertions.
Finally~\eqref{eq:kubilius} and the quantitative Dickman comparison
give all three main-term descriptions uniformly in $M$.
\end{proof}
\section{The first-order law of the signed cells}\label{sec:cells}
The error in Theorem~\ref{thm:transition} is sharp in order already at
$M=1$, where $F(0)=0$. To resolve that scale, we keep the signs on
individual cells. A nonempty cell $c$ has size $k_c$, contains $j_c$
positive signs, and has common rough cofactor $r_c$. For a real score
$h(k,j)$ and a nonnegative cofactor weight $w$, put
\[
 T_X(h,M;w)=\frac1X\sum_c w(r_c)h(k_c,j_c).
\]
The score $|2j-k|$ gives the optimal sign correlation at weight one;
the score $1$ on nonempty cells gives the best probability of guessing
the integer. We allow all scores satisfying
\begin{equation}\label{eq:score}
 h(0,0)=0,\qquad |h(k,j)|\le1+|2j-k|\quad(0\le j\le k,\ k\ge1).
\end{equation}
Let $J_k\sim\operatorname{Bin}(k,1/2)$ and set
$\widehat h(k)=\E h(k,J_k)$. For $m=qM+b$, $0\le b<M$, define
\begin{equation}\label{eq:AM}
 G_{M,h}(m)=(M-b)\widehat h(q)+b\widehat h(q+1),\qquad
 A_M(h)=\sum_{m\ge1}\frac{G_{M,h}(m)}{m^2-1/4}.
\end{equation}
For $m\le M$, at most $m$ classes are occupied. For $m>M$,
Cauchy--Schwarz gives $|G_{M,h}(m)|\le M+\sqrt{Mm}$.
Thus $A_M(h)\ll1+\log M$ uniformly over~\eqref{eq:score}.

\begin{theorem}[First-order signed cell law]\label{thm:cells}
Put $\ell_M=\log M$, $h_1=\widehat h(1)$, and
\[
 E_X(M)=L\log\!\left(\frac{L}{L-\ell_M}\right)-\ell_M .
\]
Uniformly for integers $1\le M\le y$ and all scores satisfying
\eqref{eq:score},
\begin{align}
 (\log y)T_X(h,M;1)&=e^{-\gamma}A_M(h)+o_C(1),\label{eq:cellrough}\\
 L T_X(h,M;\one_{\mathrm{prime}})&=A_M(h)+h_1 E_X(M)+o_C(1),\label{eq:cellprime}\\
 T_X(h,M;\Lambda)&=A_M(h)+o_C(1).\label{eq:cellLambda}
\end{align}
Under the law proportional to $\Lambda(R_0)$, divide
\eqref{eq:cellLambda} by $\EX\Lambda(R_0)$ and multiply by $\log y$.
The resulting main term is $e^{-\gamma}A_M(h)$ with error $o_C(1)$.
\end{theorem}

A cofactor weight changes the frequency of a cell while preserving the
conditional law inside it. In \eqref{eq:cellprime} the difference between
the local prime density $1/\log r$ and $1/\log X$ on singleton cells
contributes $h_1E_X(M)$. Since
$E_X(M)=\ell_M^2(1+O(\ell_M/L))/(2L)$, a fixed score with $h_1\ne0$
has main term $A_M(h)$ alone to additive $o(1)$ exactly when
$\ell_M=o(\sqrt L)$. If $\ell_M/\sqrt L\to t<\infty$, the correction
tends to $h_1t^2/2$. Weighting a prime by $\log r$ cancels this density
variation in \eqref{eq:cellLambda}. The prime-indicator statistic in
\eqref{eq:cellprime} uses the common denominator $X$.

\subsection{Summing over the least candidate in a class}
Write $\alpha=X/r$. Fix an integer $J\ge2$ and first retain
$1/2\le\alpha<JM+1/2$. Temporarily admit every integer multiplier
in $(\alpha,2\alpha]$. Since $M\le y$, each rough $r$ is invertible
modulo $M$. The observed residues therefore partition these multipliers
into classes modulo $M$. A nonempty class has a least member $s$,
and its full list is $s,s+M,\ldots,s+(k-1)M$, with $k\le J+1$.
The two conditions
\[
 s-M\le\alpha<s,\qquad s+(k-1)M\le2\alpha<s+kM
\]
specify a single interval $I_{s,k}$ of $r$ after the cutoff on
$\alpha$. A list may persist through many changes in the other residue
classes. Summing by its least member counts that list only once
for each $r$.

\begin{lemma}[Comparison for lists with a prescribed least member]\label{lem:lists}
Fix $J$, $1\le k\le J+1$ and a dyadic block $U\le s<2U$, $U\ge1$.
For each $s$ choose any subinterval $I_s\subseteq I_{s,k}$, possibly
empty. Write $s_i=s+iM$ for $0\le i<k$. Apply $S_y$ coordinatewise to
\[
 \mathbf b_s(r)=\bigl(r,(s_i r+1,3s_i r+1,3s_i r+2)_{0\le i<k}\bigr).
\]
Let $f_s(r)$ be any real function of this vector of small parts with
$|f_s|\le1$. Denote its model mean by $\mu_s$ for independent Haar
coordinates $r_p\in\Z_p$, $p\le y$, and by $\mu_s^\times$ for Haar
coordinates on the local units. For every fixed $A>0$,
\[
 \sum_{U\le s<2U}\left|\sum_{r\in I_s\cap\Z} f_s(r)-|I_s|\mu_s\right|
 \ll_{A,C,J} X L^{-A}.
\]
For prime $r$ the same assertion holds with main term
$\mu_s^\times\int_{I_s}du/\log u$, or with main term
$\mu_s^\times|I_s|$ when the primes are weighted by $\log r$.
All three estimates are uniform for $M\le y$.
\end{lemma}
\begin{proof}
For a nonempty interval, $s_i\le2s$, $r\asymp X/U$ and
$U\le 2Jy+2=X^{o(1)}$. Apply the divisor inversion in
Lemma~\ref{lem:transfer} to the $d_0=1+3k$ coordinates, with
$\prod_j d_j\le X^{1/10}$. Its coefficient is at most
$\prod_j2^{\omega(d_j)}$. A compatible tuple prescribes one class
modulo the least common multiple of the reduced moduli. The rounding
error over the block is $O_J(UX^{1/10}L^{O_J(1)})$.

For the discarded tuples, the analogue of \eqref{eq:marginal} for
each fixed offset $i$ is
\[
 \sum_{U\le s<2U}\ \sum_{r\in I_s\cap\Z}G((s+iM)r)
 \le \sum_{n\le2X}\tau(n)G(n)\qquad(G\ge0).
\]
Indeed $s+iM$ is a divisor of $n$ and fixes both $s$ and $r$.
The marginal of $r$ is bounded by $O(U)$ copies of an interval of
length $O(X/U)$. Thus H\"older's inequality, the divisor moments
and \eqref{eq:moment} bound the total Rankin remainder by
$O_{v,J,C}(X L^{c_J-Cv/(10d_0)})$, with $c_J$ independent of $v$.
The Haar remainder has the same bound, since
$\sum_s|I_s|\ll X$ on the block and the content of each form is at most
two. Choose $v$ after $A,J,C$. This is where summing over $s$ avoids
a factor $X/|I_s|$ for short individual intervals.

For prime $r$, a compatible reduced modulus $q$ in a retained tuple
satisfies $q\le X^{1/10}$. A factor removed from a congruence modulus
divides the content of its form, so every $d_j$ divides $2q$.
The total coefficient at $q$ is $\ll_J\tau(2q)^{O_J(1)}$.
Nonunit classes contain no prime of $I_s$, since $r>q$ for large $X$.
The endpoint form of Bombieri--Vinogradov
\cite[Theorem~1.1]{Sedunova}, on $r\asymp X/U$, absorbs these weights
by Cauchy--Schwarz as in Lemma~\ref{lem:transfer}. It gives
$O_{A,J}((X/U)L^{-A})$ per $s$ for the retained tuples, including
arbitrary endpoints. The tails use the integer majorant just proved
and its local-unit analogue. Partial summation gives the logarithmically
weighted prime assertion, using the estimate for arbitrary subintervals
with two further powers of $L$ to spare.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cells}]
On the complete list put
$Z_{s_i}(r)=\lambda(s_i)\ly(s_ir+1)\ly(3s_ir+1)\ly(3s_ir+2)$.
This agrees with the target for each smooth $s_i$ and rough $r$.
Deleting a nonsmooth multiplier from a list of length at most $J+1$
changes its score by $O_J(1)$. Any deleted multiplier satisfies
$y<s_i\le 2Jy+1$ and is $p t$ for some $p>y$ and $t\le 2J+1$.
Their reciprocal sum is $O_J(1/\log y)$ by the prime upper bound.
For a given multiplier $u$ there are $O(X/(u\log y))$ rough
cofactors and $O(X/(uL))$ prime cofactors in its dyadic interval.
These bounds follow from the upper sieve and $u=X^{o(1)}$.
With logarithmic prime weights the bound is $O(X/u)$.
In each of the three normalizations the total cost is $o_{C,J}(1)$.

On a fixed complete list expand its score in products of its $k$
signs. The constant coefficient is $\widehat h(k)$, and all other
coefficients are $O_J(1)$ uniformly in $h$. In a nonempty product
the largest selected multiplier $s_*$ has the unique rational root
$-1/(3s_*)$. Among $s_i,3s_i,3s_i/2$ the largest ratio is attained
only there. Away from primes dividing slopes or nonzero determinants,
coincident roots give the same valuations. If $d\ge1$ roots occur
with odd multiplicity, the local signed factors for a good prime are
\[
 1-\frac1p-\frac{2d}{p+1}\quad\text{with roughness},\qquad
 1-\frac{2dp}{p^2-1}\quad\text{on units}.
\]
The exceptional primes above $L^3$ divide an integer of size
$X^{O_J(1)}$ and have reciprocal sum $O_J(L^{-2})$. Mertens'
theorem bounds the two products by $L^{-3+o_J(1)}$ and
$L^{-2+o_J(1)}$. Primes below $L^3$ cost only $L^{o_J(1)}$ in these
bounds. The harmless factors $\lambda(s_i)$ may be fixed separately
on each list.

Apply Lemma~\ref{lem:lists} to the signed products and to the
constant term, with the roughness indicator included for integer $r$.
There are $O_J(1+\log(2M))$ blocks and a bounded number of
subsets per list for fixed $J$. The sum of interval lengths is
$O_J(X(1+\log(2M)))$. The nonconstant terms therefore contribute
$o_{C,J}(1)$ to each rescaled score: even using $\log M\le L$,
the integer error is $\ll_J (\log y)(1+\log(2M)) L^{-3+o_J(1)}$
and the prime errors are $\ll_J (1+\log(2M)) L^{-2+o_J(1)}$.
The accumulated transfer errors are negligible by choosing $A>4$.

There are $m=\lfloor 2\alpha\rfloor-\lfloor\alpha\rfloor
=\lfloor\alpha+1/2\rfloor$ consecutive candidates. Their mean
scores sum to $G_{M,h}(m)$. Substitution $r=X/\alpha$ thus gives
the retained model integral
\[
 A^{(J)}=\int_{1/2}^{JM+1/2}
       G_{M,h}(\lfloor\alpha+1/2\rfloor)\frac{d\alpha}{\alpha^2}
   =\sum_{m\le JM}\frac{G_{M,h}(m)}{m^2-1/4}.
\]
Its multiplier for integer $r$ is $(\log y)V(y)$, and for
logarithmically weighted primes it is one. The prime number theorem
and partial summation give $(\log y)V(y)=e^{-\gamma}
(1+O((\log y)^{-2}))$, with enough precision for
$|A^{(J)}|\ll_J 1+\log(2M)$.

For primes counted with weight one and rescaled by $L$, the integrand
acquires the factor $L/(L-\log\alpha)$. Write
$v(\alpha)=\log\alpha/(L-\log\alpha)$ for its excess over one.
Up to $\alpha=M+1/2$, apart from the endpoint, $G_{M,h}(m)=m h_1$.
On $[1,M]$ replacing $m$ by $\alpha$ in the excess integral
costs $O(L^{-1}\int_1^\infty (\log u)u^{-2}du)$.
The endpoint pieces $[1/2,1]$ and $[M,M+1/2]$ cost $O(L^{-1})$.
Above $M+1/2$ the integral of $|G|/\alpha^2$ is $O(1)$ by
\eqref{eq:AM}, and $\sup|v|\ll_J\log(2M)/L=o(1)$ on the
retained range. The resulting extra term is
\[
 h_1\int_1^M\frac{\log u}{L-\log u}\frac{du}{u}+o_J(1)
   = h_1 E_X(M)+o_J(1).
\]

For $\alpha\ge JM+1/2$, \eqref{eq:score} bounds the score by the
number of occupied cells plus the sum of the absolute signed sums.
There are at most $M$ cells per $r\le X/(JM)$. The upper sieve
bounds the rescaled contribution from their number by $O_C(1/J)$
for each weight. In the signed term all multipliers exceed $JM$.
Sum Lemma~\ref{lem:dispersion} over the dyadic ranges starting at
$JM$, with the same interval restriction on $r$. Its square-root
sum costs $O_C(J^{-1/2})$, and \eqref{eq:moment} treats
$s>X^{1/10}$. For a prime weighted by $\log r$, use
$\log r\le L+O(1)$. The omitted part of $A_M(h)$ is also
$O(J^{-1/2})$ uniformly in $M$. Take $X\to\infty$ at fixed $J$
and then let $J\to\infty$.

Finally, proper prime powers $r\ge X^{9/10}$ contribute
$O(X^{-1}X^{1/10}X^{1/2}L^2)$ to the normalized score since
$|h(k,j)|\le2k$. For smaller $r$, every row has $s>X^{1/10}$
and its weighted mass is $O_{A,C}(L^{1-A})$ by \eqref{eq:moment}.
Summing the prime number theorem over smooth $s\le X^{1/10}$
in the dyads $(X/s,2X/s]$ gives, with the same tail estimate,
\begin{equation}\label{eq:lambda_normalizer}
 \EX\Lambda(R_0)=V(y)^{-1}\bigl(1+O_{A,C}(L^{-A})\bigr).
\end{equation}
This proves the assertions for $\Lambda$, including the normalized
law, since $(\log y)V(y)$ has the precision established above.
\end{proof}

\subsection{Which finite cells contribute}
For $h(k,j)=|2j-k|$, let
$g_k=\E|\eps_1+\cdots+\eps_k|$, where the $\eps_i$ are independent
fair signs, and set $g_0=0$. Write $A_M=A_M(h)$. Adding a candidate
adds one sign to one residue class. Since
$g_{q+1}-g_q=\Prob(\sum_{i=1}^q\eps_i=0)$, summation by parts gives
\begin{equation}\label{eq:return}
 A_M=\sum_{q\ge0}\Prob\left(\sum_{i=1}^q\eps_i=0\right)
                 \sum_{j=qM+1}^{(q+1)M}\frac1{j-1/2}.
\end{equation}
Here $1/(m^2-1/4)=1/(m-1/2)-1/(m+1/2)$. For $M=1$,
the generating function of return probabilities yields
\[
 A_1=\int_0^1\frac{t^{-1/2}}{\sqrt{1-t^2}}\dd t
    =\frac{\sqrt\pi\,\Gamma(1/4)}{2\Gamma(3/4)}.
\]
Write $b_M=\sum_{j=1}^M(j-1/2)^{-1}=2H_{2M}-H_M$. This is the
$q=0$ term in \eqref{eq:return}.

For guessing the integer, the score is one per occupied cell, so
$G_{M,h}(m)=\min(m,M)$. For certifying it, the score is
$\one_{k=1}$, giving $G_{M,h}(m)=\max(0,\min(m,2M-m))$.
Summing first differences gives, uniformly for $M\le y$,
\begin{align}
 (\log y)B_X(M)&=e^{-\gamma}b_M+o_C(1),\label{eq:guess}\\
 (\log y)Q_X(M)&=e^{-\gamma}(2b_M-b_{2M})+o_C(1).\label{eq:certify}
\end{align}
Along any growing modulus in this range, their rescaled difference
tends to $e^{-\gamma}\log2$.

For any $\Phi$ with $|\Phi(x)|\le x$ on $[0,1]$, take
$h(k,j)=k\Phi(|2j-k|/k)$ on nonempty cells.
Theorem~\ref{thm:cells} gives the first-order term of
$\EX\Phi(|m_M|)$ uniformly over these functions. For $\Phi(x)=x^2$,
$\widehat h(k)=1$ for $k\ge1$, so
\[
 \EX m_M^2=B_X(M)+o_C(1/\log y).
\]
For $\Phi(x)=1-h_2((1+x)/2)$, Theorem~\ref{thm:cells} gives the
corresponding first-order series for mutual information, with its
own score $A_M(h)$ and the $O((\log y)^{-2})$ entropy correction.
For $\Phi(x)=\one_{x=1}$ it gives sign certification: the score is
$k$ on monochromatic cells, rather than one on singleton cells.

For $M=1$ and each fixed $k\ge1$, the rescaled row probability of
a cell of size $k$ with $j$ positive signs is
\begin{equation}\label{eq:rowcell}
 \lim_{X\to\infty}(\log y)\PX(k_{O_1}=k,j_{O_1}=j)
 =e^{-\gamma}\frac{k}{k^2-1/4}\,2^{-k}\binom{k}{j}.
\end{equation}
Apply the theorem to the score supported at $(k,j)$, and multiply
by $k$. To sum over all monochromatic cells, apply the theorem
directly to $\Phi(x)=\one_{x=1}$; this also controls the tail.
The resulting coefficient is
\[
 \sum_{k\ge1}\frac{k2^{1-k}}{k^2-1/4}
 =3\sqrt2\log(1+\sqrt2)-2.
\]
For the evaluation, split $k/(k^2-1/4)$ into half the sum of
$(k\pm1/2)^{-1}$ and sum the odd-power series for
$\operatorname{arctanh}(1/\sqrt2)$. Since $b_1=2$ and
$2b_1-b_2=4/3$, Corollary~\ref{cor:constants} follows, including
its weighted version.

\subsection{The four decision corrections}\label{subsec:wider}
At a growing modulus the four decisions share the Dickman main term.
Their first corrections can still be separated throughout $M\le y$.
Write
\[
 c_{\rm sign}=\sum_{j\ge1}4^{-j}\binom{2j}{j}
                   \log\!\left(1+\frac1{2j}\right),\qquad
 c_{\rm mono}=-\sum_{j\ge2}\frac{j-1}{2^j}
                   \log\!\left(1+\frac1j\right).
\]

\begin{theorem}[Decision corrections]\label{thm:wider}
Let $M\to\infty$, $M\le y$, and $a=\log M/\log y$. For each quantity
$T$ in the table,
\[
 (\log y)\bigl(T-F(a)\bigr)
       \longrightarrow e^{-\gamma}\bigl(\gamma+2\log2+c\bigr).
\]
The same limits hold for the corresponding decisions under the
probability law proportional to $\Lambda(R_0)$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Decision quantity $T$ & $c$\\
\midrule
Integer certified, $Q_X(M)$ & $-\log 2$\\
Sign certified, $\PX(|m_M|=1)$ & $c_{\rm mono}$\\
Integer guessed, $B_X(M)$ & $0$\\
Optimal sign correlation, $D_X(M)$ & $c_{\rm sign}$\\
\bottomrule
\end{tabular}
\end{center}
In particular the advantage in sign success probability over a fair
guess is $D_X(M)/2$.
\end{theorem}

\begin{proof}
Counting occupied classes gives \eqref{eq:guess}. Since
$b_M=2H_{2M}-H_M=\log M+\gamma+2\log2+o(1)$ and
$F(a)=e^{-\gamma}a$ for $a\le1$, this gives the third row.
Equation~\eqref{eq:certify} gives the first. For the last row
subtract $b_M$ in \eqref{eq:return}. At a fixed $q\ge1$ the inner
sum tends to $\log(1+1/q)$ and is $O(1/q)$. The return probability
is $O(q^{-1/2})$, so dominated convergence gives $c_{\rm sign}$.

For sign certification the expected score on a class of size $q$
is $w_q=q2^{1-q}$ for $q\ge1$, with $w_0=0$. Each new multiplier
increases $G_{M,h}$ by $w_{q+1}-w_q$ when it enters a class of
size $q$. The summation by parts used in \eqref{eq:return} now
has first block $b_M$. At $q\ge1$, the increment is
$(1-q)2^{-q}$. The remaining blocks thus converge absolutely to
$c_{\rm mono}$. All four applications of Theorem~\ref{thm:cells}
also hold with the normalized von Mangoldt weight.
\end{proof}

Numerically $c_{\rm mono}\simeq-0.2628$ and $c_{\rm sign}\simeq0.6253$.
To see that $-\log2<c_{\rm mono}<0<c_{\rm sign}$, observe that
the positive weights $(j-1)2^{-j}$ for $j\ge2$ sum to one, and
$\log(1+1/j)<\log2$ there. Thus nonsingleton cells with a common
sign contribute at the same $1/\log y$ scale as the extra success
of an integer guess. For comparison, \eqref{eq:kubilius} gives
$\PX(S_0\le M)=V(y)H_M+O_{A,C}(L^{-A})$ on this range. Its
correction to $F(a)$ is $e^{-\gamma}\gamma/\log y+o(1/\log y)$.
The scalar friable-component expansion is classical
\cite[Lemma~2.1, (2.2)]{Tenenbaum2006}. The other constants above
come from the sizes and sign compositions of the observation cells.
\section{Other multiplicative signs}\label{sec:signs}
The arithmetic reason for a fair sign on a bounded cell was the unique
root belonging to its largest multiplier. This permits changes at all
four sites. Replace $Z$ by
\[
 Z_f=a_X(S_0)f_1(S_1)f_2(S_2)f_3(S_3),
\]
where $a_X$ is any sign-valued function and the $f_i$ take values in
$\{-1,1\}$ and are multiplicative on coprime arguments. They may all
depend on $X$.

\begin{proposition}\label{prop:signs}
If, for a fixed $\eta>1/2$,
\begin{equation}\label{eq:negativeprimes}
 \sum_{\substack{p\le y\\f_2(p)=-1}}\frac1p\ge\eta\log\log y,
\end{equation}
then the unweighted conclusions of Theorems~\ref{thm:transition}
and~\ref{thm:cells} hold uniformly for these functions, with the same
main terms. At $\eta=1/2$ there are such families for which
\[
 \liminf_{X\to\infty}(\log y)D_{X,f}(1)\ge e^{-\gamma}A_1+1,
\]
where $D_{X,f}$ denotes the sign correlation for $Z_f$.
\end{proposition}

\begin{proof}
For a generic pair, the two distinct roots of $3sr+1,3tr+1$ give
negative sign whenever the corresponding valuation is exactly one
at a prime counted in~\eqref{eq:negativeprimes}. At a good
$p>L^3$, the local signed mean is positive and at most
\[
 1-\frac1p-4\one_{f_2(p)=-1}(p^{-1}-p^{-2}).
\]
Prime-power divisor increments still have modulus at most two.
After excluding small and exceptional primes, the product is
$L^{-1-4\eta+o(1)}$. In Lemma~\ref{lem:dispersion}, the generic
contribution becomes $L^{-1-2\eta+o(1)}$ per band; summing $O(L)$
bands costs $o(1/\log y)$ when $\eta>1/2$.

For any nonempty product on a bounded candidate list, the largest
$s_*$ supplies a unique root with the prescribed sign. Its local
product is $L^{-1-2\eta+o(1)}$ before conditioning on roughness.
Lemma~\ref{lem:lists} applies to these signs with the same divisor
majorant, uniformly in their values. After summing the retained list
lengths and rescaling, the error is
$\ll_{C,J}(\log y)(1+\log(2M))L^{-1-2\eta+o(1)}
\le L^{1-2\eta+o(1)}=o(1)$ throughout $M\le y$. The integer-reconstruction counts are
independent of the signs, and all claimed unweighted conclusions
follow.

For the endpoint, choose a terminal segment $\mathcal P$ of primes
up to $y$ whose reciprocal sum is
$(\log\log y)/2+o(1)$, stopping as soon as the required lower bound
is reached. Its smallest prime tends to infinity by Mertens'
theorem. Set $a_X=f_1=f_3=1$, set $f_2(p^a)=-1$ for
$p\in\mathcal P$ and $a\ge1$, and set all other prime-power
values to one. One-form divisor truncation gives
\[
 \EX Z_f=\prod_{p\in\mathcal P}(1-2/p)+O_C(L^{-3})
        =\frac{1+o(1)}{\log y}.
\]
On a fixed list of multipliers the roots $-1/(3s)$ are distinct at
all sufficiently large primes. Their reciprocal mass diverges, and
the local factors on rough units are $1-2d/(p-1)$ for $d\ge1$
selected rows. Thus nonempty products vanish after conditioning on
roughness, by the same truncation.

For fixed $J$, cells with $X/r<J+1/2$ have total signed mass
$o_J(1/\log y)$, whereas the sum of their absolute signed masses is
\[
 \frac{e^{-\gamma}\displaystyle\sum_{m\le J}
                 g_m/(m^2-1/4)+o_J(1)}{\log y}.
\]
The remaining cells contribute at least the absolute value of their
combined signed mass, which is $(1+o_J(1))/\log y$.
Letting $J\to\infty$ proves the endpoint assertion.
\end{proof}

The endpoint example concerns universality of the first-order signed
coefficient for this family of functions that varies with $X$. It does
not contradict the additive $O(1/\log y)$ transition formula, and it
does not give a necessary condition for cancellation of every fixed
multiplicative function.
\section{Residues of neighbouring cofactors}\label{sec:residues}
Suppose the observer sees $O_M$ and also $R_1,R_2,R_3\bmod M$.
Let $V_X(M)$ be the optimal correlation with the original target $Z$.
These extra residues constrain candidates inside each cell. We retain
them in the local signed measure, so the comparison remains valid
for a test chosen after observing the residues.

\begin{proposition}\label{prop:residues}
For each fixed $M$, $V_X(M)\asymp_{M,C}1/\log y$.
Uniformly up to $M\le L^{4/3+o(1)}$, one has
$V_X(M)\le L^{-1+o(1)}$. For every fixed $\eps>0$,
$V_X(M)=o(1)$ uniformly up to $M\le L^{2-\eps}$.
\end{proposition}

\begin{proof}
The lower bound follows by ignoring the extra observations and
using Theorem~\ref{thm:cells}. In a band $s\asymp U$, put
$W_0=X/U$. The first Cauchy factor counts
$O(M^4W_0/\log y)$ groups. The square sum retains equality of
the origin residue and all three neighbouring cofactor residues.
Pairs with coincident rational roots still cost
$O(W_0/\log y)$ each. For the other pairs we need the signed
Haar measure retaining all six neighbour residues and roughness.
We shall bound its full $\ell^1$ norm by $L^{-7+o(1)}$.

\paragraph{The residue-preserving transfer.}
Fix a desired saving $B>0$ and assume $M\le L^2$.
First separate the primes dividing $M$. If $M=1$ this step is
empty; otherwise put
\[
 Q=M^b,\qquad b=3+\left\lceil(B+4)\frac{\log L}{\log2}\right\rceil,
 \qquad Q=X^{o(1)}.
\]
Discard a pair at $r$ when a neighbour has $p$-valuation at least
$(b-1)v_p(M)$ for some $p\mid M$. Per pair the actual and Haar
costs are $O_B(W_0L^{-B-1}+\log(2M))$, using at most two solutions
for each divisibility condition. For every remaining class of
$r\bmod Q$, the complete $M$-supported part $a$ of each neighbour
is known, and $aM\mid Q$. Its quotient after division by $a$ is
therefore known modulo $M$. Dividing by the remaining invertible
small part determines the rough residue. Roughness at primes of
$M$ is fixed on the class as well.

With this class held fixed, any bounded test is a function of the
seven small parts supported outside $M$. Multivariate inversion
has coefficients bounded by $\prod_i2^{\omega(d_i)}$, as in
Lemma~\ref{lem:transfer}. Truncating at
$\prod_i d_i\le X^{1/10}$ costs
$O(QX^{1/10}L^{O(1)})$ in rounding per pair. For the tails,
reunite the disjoint classes before applying the moment bounds.
Each $s$ has $O(U)$ partners if congruence restrictions are
temporarily dropped. The argument of~\eqref{eq:marginal} then
gives aggregate error $O_{B,C}(W_0U^2L^{-B})$, uniformly over all
bounded tests and all pairs.

On a finite residue space $\Omega$, the dual identity for a signed
measure is
\begin{equation}\label{eq:signedduality}
 \|\sigma\|_1=\sum_{\omega\in\Omega}|\sigma(\omega)|
 =\sup_{F:\Omega\to[-1,1]}
      \left|\sum_{\omega\in\Omega}F(\omega)\sigma(\omega)\right|.
\end{equation}
We use this full norm, not half of it. The preceding coefficient
and tail bounds hold uniformly for a separate test on every pair.
We may therefore take the suprema in~\eqref{eq:signedduality}
after transferring. No additional sum over residue vectors, and
no factor $M^6$, is incurred.

\paragraph{Cancellation with the residues retained.}
Work on $((\Z/M\Z)^\times)^6$. Let $e$ be point mass at the
identity, $e_{i,p}$ point mass at $p$ on axis $i$, and $u_i$ uniform
mass on that axis. Retaining the small parts in this group is
equivalent to retaining the rough residues: inversion and
multiplication by fixed residues merely relabel the observations.

Put $w=\exp(L^\alpha)$ for fixed $0<\alpha<1$. At a good prime
$w<p\le y$, the root zero is excluded and the six simple roots
have negative sign at valuation one. The signed local measure
$\nu_p$ satisfies
\[
 \nu_p=(1-7/p)e-p^{-1}\sum_{i=1}^6e_{i,p}+O_{\ell^1}(p^{-2}),
\]
and its convolution logarithm is
\[
 \log_*\nu_p=-p^{-1}\left(7e+\sum_{i=1}^6e_{i,p}\right)
              +O_{\ell^1}(p^{-2}).
\]
The logarithm converges absolutely since
$\|\nu_p-e\|_1=O(1/p)$. Let $H=\sum_{w<p\le y}1/p$.
Siegel--Walfisz and partial summation give
\[
 \left\|\sum_{\substack{w<p\le y\\p\ \mathrm{good}}}
                   \frac{e_{i,p}}p-Hu_i\right\|_1=o(1).
\]
Indeed, for $v\ge w$ the moduli satisfy
$M\le(\log v)^{2/\alpha}$; a sufficiently large logarithmic
saving absorbs the number of reduced classes. Omitting slope
and determinant primes costs $O(L/w)$.

The group is abelian and $u_i*u_i=u_i$. Therefore
\[
 \exp_*(-Hu_i)=e+(e^{-H}-1)u_i,\qquad
 \|\exp_*(-Hu_i)\|_1\le2.
\]
Every other local measure has norm at most one. Exponentiating
the sum of convolution logarithms bounds the full norm by
$2^6e^{-7H+o(1)}$. Since
$H=(1-\alpha+o(1))\log L$, taking arbitrarily small fixed
$\alpha>0$ gives $L^{-7+o(1)}$.

\paragraph{Summing over multiplier bands.}
For fixed $M$, the resulting per-band estimate is
$O_{M,C}(L^{-4+o(1)}+U^{-1/2}/\log y)$. Summing the bands, with
the small-part tail as before, gives $O_{M,C}(1/\log y)$.
For growing $M$, first bound $s\le2L^{12}$ by the upper sieve,
at cost $O(\log L/\log y)$. On larger bands rough $r$ is coprime
to $M$, and equality of origin residues forces $s\equiv t\pmod M$.
There are $O(U^2/M)$ generic pairs and $O(U)$ exceptional pairs.
Choosing $B$ large absorbs the transfer error after these
restrictions. The Cauchy factors and summation give
\begin{equation}\label{eq:residuebound}
 V_X(M)\ll_C\frac{\log L}{\log y}
       +M^{3/2}L^{-3+o(1)}+\frac{M^2L^{-6}}{\log y}.
\end{equation}
The two uniform ranges follow by substitution.
\end{proof}

The exponents $4/3$ and $2$ describe sufficient ranges established
by this estimate. No converse or optimality assertion for these
exponents is made.
\section{Reconstruction from unlabelled products}\label{sec:products}
The labelled pair $(R_0,R_1)$ fixes $n$ modulo $R_0R_1$, since the
two cofactors divide consecutive integers. Large labelled quotients
therefore identify the row by the Chinese remainder theorem. Their
product erases the assignment of each prime factor to a site.

Almost-everywhere recovery from this unlabelled product follows from
an earlier polynomial-ratio estimate of Wang and
Xu~\cite[Lemma~2.7]{WangXu2024}. We give the deduction, then retain
the special square identities to obtain a more precise collision
count with the size of the removed factor left as a parameter.

\begin{theorem}[Reconstruction from products]\label{thm:products}
Let $A(n)=an+b$ and $B(n)=cn+d$ be fixed affine forms with positive
integer slopes, integer intercepts and $ad-bc\ne0$. The product
$R_y(A(n))R_y(B(n))$ identifies $n$ within the entire dyad, except
on $O_{A,B,H,C}(XL^{-H})$ rows for every fixed $H>0$.
The same conclusion holds for $\prod_{i=0}^3R_i$.
\end{theorem}

\begin{proof}[Deduction from Wang--Xu]
Let $P=AB$, or let $P(n)=n(n+1)(3n+1)(3n+2)$, and put
$S(n)=S_y(P(n))$, $T(n)=R_y(P(n))$. Complete multiplicativity
of $S_y$ and $R_y$ makes $T(n)$ the observed product.
If $S(n)\le Y$ and $T(n')=T(n)$ for rows in the dyad, write
\begin{equation}\label{eq:ratio}
 \frac{P(n')}{P(n)}=\frac{S(n')}{S(n)}=\frac uv,
 \qquad (u,v)=1.
\end{equation}
Then $v\le Y$ and $u\ll_PY$, because $P$ varies by a bounded
factor on a large dyad. There is no restriction on $S(n')$.
The ratio $u=v$ gives $n=n'$ by eventual strict monotonicity.

Wang--Xu's lemma states, for a polynomial $P$ of degree $d_P$
with at least two distinct complex roots, that
\[
 \sum_{1\le a<b\le T}
 \#\{x,z\le N:aP(z)=bP(x)\}
 \ll_{d_P,\eps}T^2N^{1/2+\eps}.
\]
Both polynomials here meet the root condition. If necessary, a
fixed translation makes their values positive on all positive
integers. Interchanging the two rows when needed and taking
$T\asymp_PY$, $N\asymp X$ bounds the distinct-ratio pairs in
\eqref{eq:ratio} by
\begin{equation}\label{eq:wangcount}
 O_{P,\eps}(Y^2X^{1/2+\eps}).
\end{equation}
The small-part moment bound, applied to each injective affine form
and combined by H\"older, gives
\[
 \#\{n\in(X,2X]:S(n)>X^{1/10}\}
 \ll_{P,C,H}XL^{-H}
\]
for every fixed $H>0$. Take $Y=X^{1/10}$ and any fixed
$0<\eps<3/10$ in~\eqref{eq:wangcount}. The power-saving collision
term is absorbed by $XL^{-H}$ for every fixed $H$.
\end{proof}

\subsection{The sharper count supplied by a square identity}
For the two-form product,
\[
 4acP(n)+(ad-bc)^2=(2acn+ad+bc)^2.
\]
For the four-form product, put $v_0=n(n+1)$. Then
$P=v_0(9v_0+2)$ and
\begin{equation}\label{eq:quarticsquare}
 9P(n)+1=(9n(n+1)+1)^2.
\end{equation}
Identity~\eqref{eq:quarticsquare} also underlies
\emph{Small roots of split quadratic congruences and fundamental
units in a quartic family}~\cite[(1.3) and Lemma~3.1]{PoulySmallRoots}.
There the observation is the complete squarefree kernel, and the
argument concerns units and separation of indices. Here the
observation removes small-prime valuations; the ratio in
\eqref{eq:ratio} is the additional datum needed to count its
collisions.

\begin{lemma}[Collision count with a bound on the removed factor]
\label{lem:pellcount}
For either fixed polynomial in Theorem~\ref{thm:products}, and
$1\le Y\le X$,
\begin{equation}\label{eq:pellcount}
 \#\left\{n\in(X,2X]:\begin{array}{l}
 S(n)\le Y,\ \exists n'\in(X,2X],\ n'\ne n,\\[-2pt]
 T(n')=T(n)
 \end{array}\right\}
 \ll_PY^2\log^2(2Y)\log(2X).
\end{equation}
No bound on the removed factor $S(n')$ of a competing row is required.
\end{lemma}

\begin{proof}
Write $U(n)^2=kP(n)+e$ using the corresponding identity, where
$e>0$ is fixed and $U$ is positive and strictly increasing on
large dyads. The ratio in~\eqref{eq:ratio} has $v\le Y$,
$u\ll_PY$ and $u\ne v$. Write $uv=Dc_0^2$ with $D$ squarefree.
Eliminating $P$ gives the exact norm equation
\begin{equation}\label{eq:norm}
 (uU(n))^2-D(c_0U(n'))^2=u(u-v)e=:K\ne0.
\end{equation}
If $D=1$, factoring the difference of squares gives
$O(\tau(|K|))$ possibilities.

If $D>1$, the positive algebraic integer
$\alpha=uU(n)+c_0U(n')\sqrt D$ generates an integral ideal of
norm $|K|$ in the maximal order of $\mathbb Q(\sqrt D)$.
A split rational prime of exponent $a$ contributes at most
$a+1$ choices of ideal exponents; an inert or ramified prime
contributes at most one. There are therefore at most
$\tau(|K|)$ such ideals.

Two positive generators of the same ideal and the same norm have
a norm-one unit as their ratio. If this ratio $\eps$ exceeds one,
its integral trace satisfies $\eps+\eps^{-1}\ge3$, and hence
$\eps\ge(3+\sqrt5)/2$. All relevant generators lie in
$[1,X^{O_P(1)}]$ for $Y\le X$, so each ideal has
$O_P(\log(2X))$ relevant generators, uniformly in $D$.
Their two coefficients determine the ordered pair $(n,n')$.
This is the ideal-and-unit method for generalized Pell
equations~\cite[Theorem~1.1 and its proof]{Conrad}; the lower bound
on a norm-one unit makes its required uniformity explicit.

Finally,
\begin{align*}
 \sum_{u\ll_PY}\sum_{\substack{v\le Y\\v\ne u}}
       \tau(|u(u-v)e|)
 &\le\tau(e)\sum_{u\ll_PY}\tau(u)
                   \sum_{\substack{v\le Y\\v\ne u}}\tau(|u-v|)\\
 &\ll_PY^2\log^2(2Y),
\end{align*}
using $\sum_{n\le t}\tau(n)\ll t\log(2t)$.
This proves~\eqref{eq:pellcount}.
\end{proof}

The bound~\eqref{eq:pellcount} improves the input
\eqref{eq:wangcount} for these specific families. With
$Y=X^{1/10}$ and the same smooth-part tail, it gives a second
proof of Theorem~\ref{thm:products}.

\subsection{The reflected product}
For integers $N$ with $3X\le N\le4X$, the observation
$R_y(n)R_y(N-n)$ recovers the unordered pair $\{n,N-n\}$,
except on $O_{H,C}(XL^{-H})$ rows, uniformly in $N$ and for every
fixed $H>0$. Use
\[
 U_N(n)=|2n-N|,\qquad U_N(n)^2=N^2-4n(N-n).
\]
The products $n(N-n)$ are comparable to $X^2$ on the dyad, so
the same bounded-ratio reduction applies. Ratio one gives exactly
the reflection symmetry. For a distinct ratio, the norm count
gains a factor $\tau(N^2)=X^{o(1)}$, uniformly in this range.
Each absolute square root has at most two origins, and a zero
root gives at most a bounded number of pairs for a fixed ratio.
The resulting collision count with $S(n)\le X^{1/10}$ is
$X^{1/5+o(1)}$; the moment bound for the two injective forms
$n,N-n$ supplies the stated logarithmic exceptional-set estimate.
\section{Three neighbouring small parts}\label{sec:neighbours}
We now change both the observation and the target. For a cutoff
$2\le z=z(X)\le7X$, let
\[
 D_1=S_z(n+1),\qquad D_2=S_z(3n+1),\qquad D_3=S_z(3n+2).
\]
The observation keeps the site labels and all prime exponents. The
target is the full sign $\lambda(n)$.

\begin{theorem}[The subpolynomial cutoff]\label{thm:neighbourthreshold}
Writing
\[
 P(X,z)=\sup_{|H|\le1}|\EX[\lambda(n)H(D_1,D_2,D_3)]|,
\]
one has, for every sequence of cutoffs in the stated range,
\[
 P(X,z)\longrightarrow0
 \quad\Longleftrightarrow\quad
 \frac{\log z}{\log X}\longrightarrow0.
\]
\end{theorem}

The necessity follows from complete revelation of one neighbour.
The sufficiency requires comparison of whole observation cells,
with their exact valuations and site labels. We first state the
distribution estimate used to sum the signed sieve remainders.

\begin{lemma}[Liouville in progressions with divisor weights]
\label{lem:liouvilleBV}
For every fixed $A>0$ and nonnegative integer $J$,
\begin{equation}\label{eq:weightedBV}
 \sum_{q\le X^{0.31}}\tau(q)^J
 \max_{\substack{a\bmod q\\(a,q)=1}}
 \left|\sum_{\substack{X<n\le2X\\n\equiv a\pmod q}}\lambda(n)\right|
 \ll_{A,J}X(\log X)^{-A}.
\end{equation}
The same holds on $(X/g,2X/g]$ for each fixed positive integer
$g$, with the constant also depending on $g$.
\end{lemma}

\begin{proof}
The classical Bombieri--Vinogradov estimate is stated explicitly
for $\lambda$ as well as $\mu$ in Shao~\cite[p.~961]{Shao}.
To pass from that exceptional-modulus formulation to a sum, split
the moduli into bands $(Q/2,Q]$. At either endpoint $x=X,2X$,
the nonexceptional moduli contribute $O_B(XL^{-B})$ on a band,
for any prescribed $B>0$. There are $O_B(QL^{-B})$ exceptional
moduli, whose uncentred sums are bounded trivially by
$O(X/Q+1)$ each. They give the same total bound. The centring
term is absorbed by the prime number theorem for Liouville,
$\sum_{n\le x}\lambda(n)\ll_D XL^{-D}$ for every fixed $D$,
and $\sum_{q\le X^{0.31}}1/\varphi(q)\ll L$.
After summing the $O(L)$ bands and increasing the input saving,
\[
 \sum_{q\le X^{0.31}}E_q\ll_BXL^{-B},\qquad
 E_q=\max_{(a,q)=1}
     \left|\sum_{\substack{X<n\le2X\\n\equiv a\pmod q}}\lambda(n)\right|.
\]
The strict power margin below $X^{1/2}$ absorbs every fixed
logarithmic loss in the distribution level.

Since $E_q\le X/q+1$, divisor moments give, for a fixed $K_J$,
\[
 \sum_{q\le X^{0.31}}\tau(q)^{2J}E_q
 \le X\sum_{q\le X^{0.31}}\frac{\tau(q)^{2J}}q
       +\sum_{q\le X^{0.31}}\tau(q)^{2J}
 \ll_JXL^{K_J}.
\]
Consequently Cauchy--Schwarz gives
\[
 \sum_q\tau(q)^JE_q
 \le\left(\sum_qE_q\right)^{1/2}
     \left(\sum_q\tau(q)^{2J}E_q\right)^{1/2}
 \ll_{B,J}XL^{(K_J-B)/2}.
\]
Choose $B>2A+K_J$. For fixed $g$, the same argument applies
at $X/g,2X/g$ with the same positive power margin.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:neighbourthreshold}]
If $D_1>X$, then $D_1=n+1$, because every proper divisor of
$n+1\le2X+1$ is at most $X$. Take
$H=\lambda(D_1-1)$ on that event and zero elsewhere. Along
any subsequence with $z\ge X^\theta$, where $0<\theta\le1$ is
fixed, the smooth-number theorem on the shifted dyad gives lower
limiting mass at least $\rho(1/\theta)>0$
\cite[Theorem~1.1]{HildebrandTenenbaum}. This proves necessity,
including for oscillating cutoffs.

Now assume $z=X^{o(1)}$. For an upper bound we may include
primes $2$ and $3$ even if the original cutoff is smaller.
Discard valuations at these primes exceeding a fixed depth $k$,
at cost $O(2^{-k})+O(1/X)$, and split into classes modulo
$Q_0=6^{k+2}$. The Haar cost obeys the same bound.
For $p\ge5$, the three neighbouring roots are distinct units.
Let $d$ be the product of all prime powers with $5\le p\le z$
marked at the three sites. Under the integer and Haar laws,
\begin{equation}\label{eq:logd}
 \E\log d\ll\log(2z).
\end{equation}
Indeed, sum $\log p$ times the divisibility probability over
$p^a$. On integers the total rounding error is
$O(z\log X/X)$, and the main term is bounded by a constant
multiple of $\sum_{p\le z}\log p/(p-1)$.
Markov's inequality permits discarding $d>X^{1/10}$ with
loss $o(1)$, for fixed $k$.

For a retained $d$, assigning each $p^a\Vert d$ to its site
prescribes a single residue class modulo $d$. After substitution,
one forbidden lift at each $p\mid d$ excludes the next power;
at an unmarked prime there are three forbidden residues.
Apply upper and lower fundamental-lemma sieves at level
$X^{1/5}$ separately to the nonnegative populations
$(1+\lambda(n))/2$ and $(1-\lambda(n))/2$.
Their dimension is at most three, uniformly in $d$, and the
ratio of the logarithmic level to $\log z$ tends to infinity.
The main term for either population is half the Haar mass
of the cell times $X(1+o(1))$~\cite[Theorem~3.6]{Ford}.
For a single retained class modulo $Q_0$, that Haar mass is
\[
 \frac1{Q_0d}
 \prod_{\substack{5\le p\le z\\p\mid d}}(1-1/p)
 \prod_{\substack{5\le p\le z\\p\nmid d}}(1-3/p).
\]
The total mass of all retained cells is at most one.

We now verify that the arithmetic remainders may be summed over
all cells. A sieve divisor $e\le X^{1/5}$ gives classes modulo
$q=Q_0de\ll_k X^{3/10}$. If $p$ divides both $d$ and $e$, its
extra occurrence enforces the next valuation: the modulus is
$de$, rather than $[d,e]$. For fixed $q$, all divisor choices,
site assignments and roots have multiplicity
$O_k(\tau(q)^J)$ for one fixed $J$. Integer rounding therefore
costs $O_k(X^{3/10}L^{O(1)})=o_k(X)$.

The classes are reduced outside $2,3$. Removing their common
divisor $g\mid Q_0$ gives a reduced class for $n/g$, and
$\lambda(n)=\lambda(g)\lambda(n/g)$ by complete
multiplicativity. For fixed $k$ the finitely many such $g$ are
covered by Lemma~\ref{lem:liouvilleBV}, since the moduli are
eventually below $X^{0.31}$. It bounds all signed remainders by
$O_{A,k}(XL^{-A})$. Summing the two nonnegative sieve bounds over
the retained cells yields total absolute signed discrepancy
$o_k(X)$. The discarded integer and Haar masses are
$O(2^{-k})+o(1)$. Taking first $X\to\infty$ with $k$ fixed,
then $k\to\infty$, proves $P(X,z)\to0$.

Gorodetsky~\cite[Theorem~2.3 and Corollary~2.5]{Gorodetsky}
gives total-variation models for general sieve sequences with
positive distribution level. The root assignments and the two
Liouville populations are the extra information retained in the
cell comparison just proved.
\end{proof}

\subsection{Recovery when every neighbouring factorization is incomplete}
The preceding necessity argument uses a completely smooth
neighbour. There is also a positive-density mechanism where all
three readings omit a prime, while every pair is shared by many
rows. A finite example is $X=4000$, $z=11$, $n=4034$:
\[
 (D_1,D_2,D_3)=(15,49,8),\qquad\lcm(15,49,8)=5880>X.
\]
Every reading is a proper divisor of its argument. In $(4000,8000]$,
the pairs $(15,49)$, $(15,8)$ and $(49,8)$ occur respectively two,
five and three times, whereas the triple occurs only at $4034$.

\begin{theorem}[Three incomplete readings]\label{thm:threeincomplete}
Fix $0<\theta\le1/120$, put $z=X^\theta$, and let
$0<\kappa<59/5$. There is a set $E$ of
$\gg_{\theta,\kappa}X$ rows recognizable from $(D_1,D_2,D_3)$.
On $E$, the triple determines $n$ in the entire dyad and every
neighbour has a prime factor above $z$. Outside
$o_{\theta,\kappa}(X)$ rows of $E$, each of the three labelled
pairs is shared by at least $X^{\kappa\theta}$ rows of $E$.
\end{theorem}

The proof uses the ineffective form of Harper's distribution
theorem. Accordingly, an effective threshold for $X$ is not
asserted.

\begin{proof}
Choose $\kappa<\sigma<59/5$ and $2<\nu<13.8-\sigma$, with
$\nu\le8$. Define $E$ by requiring $n\equiv1\pmod{24}$,
all readings incomplete,
\begin{equation}\label{eq:criteriaE}
 \lcm(D_1,D_2,D_3)>X,\qquad D_iD_j\le X/z^\sigma\quad(i\ne j).
\end{equation}
Divisibility by the three readings prescribes a unique class
modulo their least common multiple, because $3\nmid D_2D_3$.
On an actual observation the congruences are compatible. A
modulus exceeding $X$ leaves at most one row in the dyad;
after recovering it, all other requirements can be checked.
Thus $E$ is recognizable. It remains to construct many such rows.

\paragraph{Prescribed prime factors.}
Write $n+1=2pd$, with $p$ prime in $(z^{32},z^{33}]$, $d$
$z$-smooth, and $pd\equiv1\pmod{12}$. Set
\[
 U_2=(3pd-1)/2,\qquad U_3=6pd-1.
\]
Both are coprime to six, and $U_3-4U_2=1$.
Require $B_ir_i\mid U_i$, using the following disjoint bands:
\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
Object&Construction&Exponent of $z$\\
\midrule
$p$&one prime in $(z^{32},z^{33}]$&$(32,33]$\\
$B_2$&twenty distinct primes in $(z^{0.87},z^{0.88}]$&$(17.4,17.6]$\\
$B_3$&twenty distinct primes in $(z^{0.90},z^{0.91}]$&$(18,18.2]$\\
$r_2$&one prime in $(z^{1.01},z^{1.02}]$&$(1.01,1.02]$\\
$r_3$&one prime in $(z^{1.03},z^{1.04}]$&$(1.03,1.04]$\\
$m$&$12B_2B_3r_2r_3$&$\le37.86$, apart from $12$\\
$m\ell^a$&$\ell^a\le z^2$&$\le39.86$, apart from $12$\\
\bottomrule
\end{tabular}
\end{center}
At fixed $p$, each choice of the unordered marked primes
prescribes one reduced class of $d$ modulo
$m=12B_2B_3r_2r_3$. The bands recover the choices from $m$,
and $p$ is invertible modulo $m$.

Put $Y=X/(2p)$. The number $N_p$ of smooth $d$ coprime to six
in the exact interval
$((X+1)/(2p),(2X+1)/(2p)]$ is
\[
 N_p=(1+o_\theta(1))\frac Y3\,
             \rho\left(\frac{\log Y}{\log z}\right)\asymp_\theta Y.
\]
This follows by inclusion--exclusion at $2,3$ and the
compact-uniform smooth-number asymptotic
\cite[Theorem~1.1]{HildebrandTenenbaum}. The forty primes in
$B_2B_3$ each remove at most $O(Y/z^{0.87}+1)$ rows from this
population. The primes in $r_2r_3$ exceed $z$ and cannot divide
$d$. Thus the coprime population in the progression main term
is $N_p(1+o_\theta(1))$, uniformly in the marked moduli.

\paragraph{The distribution margin.}
Use the ineffective form of Harper's
Theorem~1~\cite{Harper}, with its maximum over reduced classes,
at both interval endpoints. The largest needed modulus is
$\mathcal Q\le12z^{39.86}$, allowing one further prime power
$\ell^a\le z^2$. Since $Y\ge\tfrac12X^{1-33\theta}$,
\begin{equation}\label{eq:Harpermargin}
 \frac{1-33\theta}{2}-39.86\theta
 =\frac12-56.36\theta\ge\frac{91}{3000}>0.
\end{equation}
The smooth population is comparable to $Y$ for fixed $\theta$.
Consequently Harper's term
$\sqrt{\Psi(Y,z)}\,\mathcal Q(\log Y)^{7/2}$ is smaller than
$Y$ by a fixed power of $X$, up to logarithms. The theorem's
remaining terms, in its ineffective form, give arbitrary
logarithmic saving. Hence the summed maximal progression
discrepancy is $O_{B,\theta}(YL^{-B})$ for every fixed $B$.

It follows that the total number of marked configurations is
$(1+o(1))\mathcal A$, where
\begin{equation}\label{eq:configmass}
 \mathcal A=\sum_p N_p\sum_m\frac1{\varphi(m)}\asymp_\theta X.
\end{equation}
Every band has positive limiting reciprocal prime mass.
For twenty distinct unordered primes, its contribution tends
to the twentieth power of that mass divided by $20!$;
repeated choices have vanishing weight. The sum of progression
errors over $p$ is $O_{B,\theta}(XL^{-B})$, because
$\sum_p1/p\ll1$ on the prescribed band.
A row has $O_\theta(1)$ markings: each marked prime is at
least $z^{0.87}$ and each affected integer is $O(X)$.

\paragraph{Unprescribed small factors.}
Discard rows on which a prime of $B_i$ divides $U_i$ twice.
Their number is bounded, even after summing over integers $q$,
by
\[
 O\left(\sum_{z^{0.87}<q\ll\sqrt X}(X/q^2+1)\right)=o(X).
\]
Also discard rows where some prime $\ell\le z$ has a power
greater than $z^2$ dividing a $U_i$. For each $\ell$, use
the first such power; its cost is $O(X/z^2+1)$, and the total
is $o(X)$. On the fixed residue class, these divisibility
conditions are affine congruences of bounded content.
Bounded marking multiplicity transfers both losses to
$o_\theta(X)$ configurations.

For surviving configurations put $E_i'=S_z(U_i)/B_i$.
Every contribution $\log\ell$ to $\log E_i'$ comes from
$\ell^a\mid U_i$ with $5\le\ell\le z$, $\ell^a\le z^2$
and $\ell\nmid m$. A prime marked at the other site is
excluded by $(U_2,U_3)=1$; the square exclusions remove
further occurrences of primes marked at the same site.
For fixed $p,m$, each remaining condition adds one reduced
class of $d$ modulo $\ell^a$. Its main term is at most
$N_p/(\varphi(m)\varphi(\ell^a))$.

A combined modulus has at most forty-three prime bases
outside $2,3$. Choosing the added base determines its
exponent and the original marked modulus, so regrouping the
progression errors has multiplicity at most forty-three.
The factor $\log\ell\le\log z$ is absorbed by an additional
logarithmic saving in Harper's theorem. Thus at each site
the sum of $\log E_i'$ is at most
\[
 \mathcal A\sum_{\substack{5\le\ell\le z\\\ell\ \mathrm{prime}}}
                 \frac{\ell\log\ell}{(\ell-1)^2}
       +o_\theta(X)
 =(1+o_\theta(1))\mathcal A\log z.
\]
Markov's inequality leaves at least
$(1-2/\nu-o(1))\mathcal A$ configurations with
$E_2'E_3'\le z^\nu$, a positive fraction since $\nu>2$.

\paragraph{From the marks to the readings.}
For these configurations,
\[
 D_1=2d,\qquad D_2=4B_2E_2',\qquad D_3=B_3E_3'.
\]
The $B_i$ are coprime to each other and to $D_1$.
Consequently
\[
 \lcm(D_1,D_2,D_3)>Xz^{17.4+18-33}=Xz^{2.4}>X.
\]
The primes $p,r_2,r_3$ make the readings incomplete.
Using $D_1\le(2X+1)/z^{32}$ gives
\[
 \begin{split}
 D_1D_2&\ll Xz^{17.6+\nu-32},\\
 D_1D_3&\ll Xz^{18.2+\nu-32},\\
 D_2D_3&\le4z^{35.8+\nu}.
 \end{split}
\]
The first two are at most $X/z^\sigma$ for large $X$ because
$\nu+\sigma<13.8$; the third is so because
$(35.8+\nu+\sigma)\theta<1$. Removing bounded marking
multiplicity proves $|E|\gg_{\theta,\kappa}X$.

For each labelled pair, the number of possible values with
product at most $X/z^\sigma$ is
$O(X\log X/z^\sigma)$, by summing
$\lfloor X/(az^\sigma)\rfloor$ over $a$.
Fibres containing fewer than $z^\kappa$ rows of $E$ cover
only $O(X\log X/z^{\sigma-\kappa})=o(X)$ rows.
Sum this bound over the three pairs to obtain the conclusion.
\end{proof}

For any prescribed sign on the dyad, evaluating it at the recovered
row and returning zero off $E$ gives correlation $|E|/X$.
The multiplicity assertion for pairs establishes ambiguity of the
integer; it gives no sign balance inside a pair cell. The stated
range of $\theta,\kappa$ comes from the displayed prime bands,
the distribution margin and the extra-factor moment bound.
\section{Returning to the full sign and changing the sampling law}
\label{sec:sampling}
Small-part parity and the full quartic sign are different targets.
Write $C_4(n)=Z(n)\prod_{i=0}^3\lambda(R_i)$. For any observation
$O$, any $O$-measurable sign $d$, and any underlying probability
measure,
\begin{equation}\label{eq:quartictransfer}
 |\E C_4(n)|\le\sup_{|W|\le1}|\E[ZW(O)]|
       +2\Prob\left(\prod_{i=0}^3\lambda(R_i)\ne d(O)\right).
\end{equation}
This follows by adding and subtracting $Zd(O)$. The first term
is controlled under the dyadic sampling laws treated above, for
the observations specified in the statements: $O_M$, or its
enrichment by the neighbouring cofactor residues in the proved
ranges. The second term requires prediction of the remaining
signs under that same observation and measure.

For example, observing the entire product $R_0R_1R_2R_3$ makes
its sign known. But Theorem~\ref{thm:products} also makes the
row recoverable with probability $1-o(1)$, so the optimal
correlation for predicting $Z$ from that product is $1-o(1)$.
The decomposition~\eqref{eq:quartictransfer} therefore supplies
no small upper bound from this observation. The fixed-form
quantity in \emph{An explicit bound below one half for a quartic
Liouville correlation}~\cite{PoulyQuartic} is moreover averaged
with a different, logarithmic measure.

For a sampled-prime experiment, let $I$ be a finite interval of
integers in $[3,\infty)$ with harmonic law
$\Prob(v)=1/(vH_I)$, where $H_I=\sum_{v\in I}1/v$.
Use the four arguments $(v,v-1,3v-1,3v-2)$ and their full
Liouville signs. At two chosen sites a prime label $p\mid m$
may be drawn with probability $v_p(m)\log p/\log m$,
including repeated draws with replacement. These probabilities
sum to one, so marginalizing the draws preserves the starting
law of $v$. If $U,D$ are the products of the two observed-site
signs and the two remaining signs, then for a transcript $O$
and any sign predictor $d(O)$,
\[
 |\E_I(UD)|\le\sup_{|h|\le1}|\E_I[Uh(O)]|
                  +2\Prob_I(D\ne d(O)).
\]
The expectations include the draw randomness. This follows
from $UD=Ud(O)+U(D-d(O))$; the general covariance comparison
appears in~\cite[Section~22]{PoulyReconstruction}.
The observation, target and sampling law must all be kept
fixed when applying either inequality.

\paragraph{Finite calculations.}
The source archive includes \texttt{verify\_finite.py} for the worked examples, cell decisions, four cofactor constants and square identities. The program \texttt{verify\_lists.py} enumerates complete residue classes by their least candidate, tests the local signs at good primes, and checks the prime-density correction against the cell integrals.

\paragraph{AI assistance.}
OpenAI's ChatGPT assisted with the arithmetic models and the original proofs. OpenAI's Codex assisted with the uniform Dickman estimate, the decision and multiplicity bounds, the bibliography and the English exposition. ChatGPT also assisted with the aggregate transfer, the weighted progression arguments and the finite calculations. Codex assisted in extending the signed cell law, deriving the prime-weight correction and preparing its reproducible checks.


\begin{thebibliography}{99}
\small
\raggedright
\setlength{\itemsep}{1pt}
\setlength{\parsep}{0pt}
\setlength{\parskip}{0pt}

\bibitem{CFMRS1999}
J.~Cassaigne, S.~Ferenczi, C.~Mauduit, J.~Rivat and A.~S\'ark\"ozy,
\emph{On finite pseudorandom binary sequences III: The Liouville function, I},
Acta Arith.~87 (1999), no.~4, 367--390.
\href{https://doi.org/10.4064/aa-87-4-367-390}{doi:10.4064/aa-87-4-367-390}.

\bibitem{Conrad}
B.~Conrad, \href{https://virtualmath1.stanford.edu/~conrad/154Page/handouts/genpell.pdf}{\emph{Generalized Pell equation}},
Math~154, Stanford University, Theorem~1.1.

\bibitem{DaboussiSarkozy2003}
H.~Daboussi and A.~S\'ark\"ozy,
\emph{On the correlation of the truncated Liouville function},
Acta Arith.~108 (2003), no.~1, 61--76.
\href{https://doi.org/10.4064/aa108-1-6}{doi:10.4064/aa108-1-6}.

\bibitem{Ford}
K.~Ford, \emph{Sieve methods}, lecture notes, University of Illinois,
Spring 2023, Theorem~3.6.
\url{https://ford126.web.illinois.edu/sieve2023.pdf}.

\bibitem{Gorodetsky}
O.~Gorodetsky, \emph{A Kubilius model for sieve-theoretic sequences},
Anal. Math.~52 (2026), no.~3, 999--1022.
\href{https://doi.org/10.1007/s10476-026-00178-w}{doi:10.1007/s10476-026-00178-w}.

\bibitem{Harper}
A.~J.~Harper, \emph{Bombieri--Vinogradov and Barban--Davenport--Halberstam
type theorems for smooth numbers}, 2012,
Theorem~1. \href{https://doi.org/10.48550/arXiv.1208.5992}{doi:10.48550/arXiv.1208.5992}.

\bibitem{HildebrandTenenbaum}
A.~Hildebrand and G.~Tenenbaum, \emph{Integers without large prime factors},
J. Th\'eor. Nombres Bordeaux~5 (1993), no.~2, 411--484.
\href{https://doi.org/10.5802/jtnb.101}{doi:10.5802/jtnb.101}.

\bibitem{IwaniecKowalski}
H.~Iwaniec and E.~Kowalski, \emph{Analytic Number Theory},
AMS Colloquium Publications~53, American Mathematical Society, 2004,
Chapter~17.
\href{https://doi.org/10.1090/coll/053}{doi:10.1090/coll/053}.

\bibitem{JaramilloYang}
A.~Jaramillo and X.~Yang, \emph{Approximation of smooth numbers for harmonic
samples: a Stein method approach},
2025, Lemma~5.2. \href{https://doi.org/10.48550/arXiv.2409.16527}{doi:10.48550/arXiv.2409.16527}.

\bibitem{Pinsky2019}
R.~G.~Pinsky, \emph{A natural probabilistic model on the integers and its
relation to Dickman-type distributions and Buchstab's function},
in \emph{Probability and Analysis in Interacting Physical Systems},
Springer Proceedings in Mathematics \& Statistics~283, Springer, 2019,
267--294.
\href{https://doi.org/10.1007/978-3-030-15338-0_10}{doi:10.1007/978-3-030-15338-0\_10}.

\bibitem{PoulyQuartic}
B.~Pouly, \emph{An explicit bound below one half for a quartic Liouville
correlation}, 2026.
\href{https://doi.org/10.5281/zenodo.24443184}{doi:10.5281/zenodo.24443184}.

\bibitem{PoulyIncidences}
B.~Pouly, \emph{Observations and Shift Decoding in Divisor Incidences},
Zenodo, 2026.
\href{https://doi.org/10.5281/zenodo.24578881}{doi:10.5281/zenodo.24578881}.

\bibitem{PoulyReconstruction}
B.~Pouly, \emph{Reconstruction and sign prediction from sampled prime factors},
2026.
\href{https://doi.org/10.5281/zenodo.24443266}{doi:10.5281/zenodo.24443266}.

\bibitem{PoulyShifted}
B.~Pouly, \emph{Shifted-cofactor cancellation and a multiplicity threshold
for product representations}, Zenodo, 2026.
\href{https://doi.org/10.5281/zenodo.24578832}{doi:10.5281/zenodo.24578832}.

\bibitem{PoulySmallRoots}
B.~Pouly, \emph{Small roots of split quadratic congruences and fundamental
units in a quartic family}, 2026.
\href{https://doi.org/10.5281/zenodo.24443299}{doi:10.5281/zenodo.24443299}.

\bibitem{Sedunova}
A.~Sedunova, \emph{A partial Bombieri--Vinogradov theorem with explicit constants},
Publ. Math. Besan\c{c}on Alg\`ebre Th\'eorie Nr. (2018), 101--110,
Theorem~1.1.
\href{https://doi.org/10.5802/pmb.24}{doi:10.5802/pmb.24}.

\bibitem{Shao}
X.~Shao, \emph{Gowers norms of multiplicative functions in progressions on average},
Algebra Number Theory~11 (2017), no.~4, 961--982.
\href{https://doi.org/10.2140/ant.2017.11.961}{doi:10.2140/ant.2017.11.961}.

\bibitem{Tenenbaum1999}
G.~Tenenbaum, \emph{Crible d'\'Eratosth\`ene et mod\`ele de Kubilius},
in K.~Gy\H{o}ry, H.~Iwaniec and J.~Urbanowicz (eds.),
\emph{Number Theory in Progress}, vol.~2, de Gruyter, 1999, 1099--1130.
\href{https://doi.org/10.1515/9783110285581.1099}{doi:10.1515/9783110285581.1099}.
\href{https://tenenb.perso.math.cnrs.fr/PPP/EK.pdf}{Author's corrected text}.

\bibitem{Tenenbaum2006}
G.~Tenenbaum, \emph{Integers with a large friable component},
Acta Arith.~124 (2006), no.~3, 287--291.
\href{https://doi.org/10.4064/aa124-3-6}{doi:10.4064/aa124-3-6}.

\bibitem{WangXu2024}
V.~Y.~Wang and M.~W.~Xu, \emph{Paucity phenomena for polynomial products},
Bull. Lond. Math. Soc.~56 (2024), no.~8, 2718--2726.
\href{https://doi.org/10.1112/blms.13095}{doi:10.1112/blms.13095}.
Lemma~2.7.
\end{thebibliography}
\end{document}